\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Arbitrary closed cluster sets for log determinants
 on cofinal chains in Baumslag's metabelian group},
 pdfauthor={Shiwei Chen},pdfsubject={Determinant approximation}}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[lemma]{Example}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathcal N}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\clust}{Clust}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\begin{document}

\title[Log determinants on cofinal chains]
 {Arbitrary closed cluster sets for log determinants on cofinal chains
 in Baumslag's metabelian group}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 19, 2026}

\begin{abstract}
After any prescribed finite quotient of Baumslag's metabelian group,
every nonempty closed subset of \([0,\log 2]\) occurs as the exact
cluster set of normalized log determinants along a cofinal normal chain
refining that quotient. The element is always \(A=1-2t(1-a)\).
Here \(G=\Z[X,X^{-1},(1+X)^{-1}]_{\rm add}\rtimes\Z^2\), the two
generators act by \(X\) and \(1+X\), respectively, \(t\) is the first
generator and \(a\) is the additive element \(1\). This group is finitely
presented, torsion-free and residually finite. The operator is injective,
has log Fuglede--Kadison determinant \(\log 2\) and a positive
Novikov--Shubin invariant, and is nonsingular on every finite quotient.
The same freedom holds for periodic-point growth of one principal action
and for fourth homology torsion of covers of one closed orientable
PL \(12\)-manifold. For the Heisenberg example of Kammeyer, which
disproves approximation along residual chains, the cofinal net converges.
We prove this by estimating the determinant defect for arbitrary finite
Heisenberg quotients and two integral Laurent polynomials of unequal
Mahler measure.
\end{abstract}

\maketitle

\section{The finite constraints}

Let \(G\) be a finitely generated residually finite group. A descending
chain of finite-index normal subgroups \(K_i\) is \emph{residual} if
\(\bigcap_i K_i=\{1\}\). It is \emph{cofinal} if for every finite-index
normal subgroup \(L\) one has \(K_i\subseteq L\) for all sufficiently
large \(i\). Equivalently, every finite quotient of \(G\) eventually
factors through the quotients in the chain. Taking normal cores shows
that one may allow arbitrary finite-index \(L\) in this definition.
Cofinality implies residuality. The converse fails already for the
subgroups \(3^i\Z\) of \(\Z\).

For \(A\in\Z G\) and a finite quotient \(F\) write \(A_F\) for the
regular matrix of its image. When this matrix is nonsingular put
\[
             m_F(A)=\frac{1}{|F|}\log|\det A_F|.
\]
Write \(m_G(A)=\log\det_{\N(G)}A\) for the infinite logarithm in
the injective case. We use natural logarithms and denote the set of
subsequential limits of a sequence by \(\clust\).

\begin{mainthm}\label{thm:A}
Set
\[
 R=\Z[X,X^{-1},(1+X)^{-1}],\qquad
 G=R_{\rm add}\rtimes\langle t,s\rangle,\qquad
 A=1-2t(1-a).
\]
Here \(\langle t,s\rangle=\Z^2\), conjugation by \(t,s\) on \(R\)
is multiplication by \(X,1+X\), respectively, and \(a\) corresponds
to \(1\in R\). For every finite-index normal \(K\lhd G\) and every
nonempty closed \(E\subseteq[0,\log 2]\), there is a strictly descending
cofinal chain \(K\supsetneq K_1\supsetneq K_2\supsetneq\cdots\) of
finite-index normal subgroups of \(G\) with
\begin{equation}\label{eq:cluster}
             \clust_{i\to\infty} m_{G/K_i}(A)=E .
\end{equation}
These are all possible cluster sets, even allowing residual chains.

The group is finitely presented, torsion-free, residually finite and
metabelian. The matrix \(A_F\) is invertible over \(\Q\) for every
finite quotient \(F\). On \(\ell^2(G)\) the operator is injective and
\[
 m_G(A)=\log 2,\qquad
 \mu_A([0,\eps])\le \frac{\rho_*}{1-\rho_*}\eps^{1/4},
 \qquad \rho_*=\frac{4}{3\sqrt 2}<1 ,
\]
where \(\mu_A\) is the trace distribution of \(|A|\).
\end{mainthm}

In particular \(E=\{0\}\) loses the entire \emph{logarithmic}
determinant. The normalized determinants then tend to \(1\).
For \(A^*A\) all logarithms double, giving the interval
\([0,2\log 2]\) for a positive operator.

\subsection{What cofinality changes}
L\"uck asked about determinant approximation in
\cite[Question~13.52]{LuckBook}. See also
\cite[Conjecture~3.15]{LuckSurvey} and
\cite[Conjecture~7.3]{KKL} for the rational matrix formulation.
In 2026 Kammeyer gave the first counterexample for ordinary residual chains
\cite[Theorem~2]{Kam}. On the integral Heisenberg group with standard
generators \(x_0,x_1\), his element \(1-2x_0+2x_1\) has infinite
determinant \(2\), and the normalized determinants along the congruence
chain of levels \(3^i\) have limsup at most \(5^{1/3}\).
Its reductions are nonsingular \cite[Proposition~9]{Kam}, as is
also immediate modulo \(2\).
The chain cannot refine a nontrivial quotient of order \(2\).

The main step in Theorem~\ref{thm:A} is density after an arbitrary
finite quotient has been prescribed. Given that quotient, we can make
\(m_F(A)\) as close as desired to any one point of the interval in
arbitrarily large refinements \(F\). This leaves room to impose every
finite constraint successively. In the Heisenberg case
Theorem~\ref{thm:D} will instead imply that a single sufficiently
strong finite constraint forces \emph{all} refinements to be close to
the infinite value.

Both examples are compatible with the determinant lower bound of Elek
and Szab\'o for sofic groups \cite[Theorem~5]{ES}, which applies in
particular to amenable groups. Kernel approximation is also consistent
with the examples since all these kernels vanish. Weak convergence of
singular distributions leaves the integral of the unbounded logarithm
undetermined. Kammeyer explains the uniform integrability obstruction
in \cite[\S4]{Kam}. Even the power bound in Theorem~\ref{thm:A}
concerns only the infinite operator. A common positive power bound
for all the finite distributions would force uniform integrability
at zero by integration of the tail.

\subsection{The mechanism}
In the subgroup \(\Z\wr\Z\) generated by \(a,t\), Fourier transform
turns \(A\) into a difference operator with independent weights
\(2(1-Z_i)\), where the \(Z_i\) are uniform on the circle. In our
finite quotients the shift closes up after \(\ell\) steps. A single
phase equal to \(1\) makes the whole cyclic determinant equal to \(1\).
The chance of avoiding all such phases will tend to \(e^{-\lambda}\)
when \(\ell/M\to\lambda\), where \(M\) is the phase denominator.
The key is to obtain this law conditionally on the part of the
character needed to retain the prescribed quotient. On the remaining
cycles we must also control cancellation inside a logarithm.

There is a related periodic calculation in Sihan Chen
\cite[Theorem~1.1 and Proposition~2.1]{Chen}. There the elements vary,
their infinite determinants approach \(1\) from above, and the
periodic lamp action retains an infinite cyclic direction. Integrating
over that direction introduces a Haar phase at the end of a period.
Here the element stays fixed and the shift has finite order. Its
return phase in the construction of Theorem~\ref{thm:A} is exactly \(1\).

\section{The infinite operator}\label{sec:infinite}

\subsection{The group}
Baumslag's group has presentation
\begin{equation}\label{eq:pres}
 \langle a,t,s\mid [t,s]=1,\ [a,tat^{-1}]=1,
                   sas^{-1}=a(tat^{-1})\rangle .
\end{equation}
See Kassabov and Riley \cite[\S1]{KR}, with the stable letters
inverted to match the conjugation convention. To identify this
presentation with our \(G\), write \(a_j=t^jat^{-j}\) in the presented
group. Neighbors commute. If commutation holds at distances up to
\(j\ge1\), conjugating \([a_0,a_j]=1\) by \(s\) gives
\[
 a_0a_1a_ja_{j+1}=a_ja_{j+1}a_0a_1.
\]
All the required commutations except that of \(a_0,a_{j+1}\) are
known, so cancellation and translation give the induction step.
Thus \(B=\langle a_j:j\in\Z\rangle\) is abelian. Its image in \(R\)
is freely generated over \(\Z\) by the monomials \(X^j\), so the map
is injective on \(B\). Since \(sBs^{-1}\subseteq B\), the increasing
union of \(s^{-i}Bs^i\), \(i\ge0\), is normal and maps isomorphically
onto \(R_{\rm add}\). Killing it leaves freely commuting \(t,s\).
This proves \eqref{eq:pres} and identifies
\(\langle a,t\rangle=B\rtimes\langle t\rangle\) with \(\Z\wr\Z\).

The abelian base and quotient give metabelianity and amenability.
Indeed \(sbs^{-1}b^{-1}\) corresponds to \(Xb\) in additive notation,
so the derived subgroup is the entire base.
Both base and quotient are torsion-free, so \(G\) is torsion-free.
The affine maps
\[
                 u\longmapsto X^i(1+X)^j u+b,\qquad b\in R,
\]
represent \(G\) faithfully over \(\Q(X)\), since the valuations at
\(0,-1\) recover \(i,j\). For a nonidentity affine matrix, clear
denominators in a nonzero entry of its difference from the identity.
Reduce at a prime for which the numerator remains a nonzero polynomial
and specialize in a finite extension field away from its roots and
\(0,-1\). This separates the element in a finite group.

\subsection{Trace and Fourier conventions}
For left convolution by \(D\) on a discrete group \(\Gamma\), let
\[
  \int f(r)\dd\mu_D(r)
     =\langle f(|D|)\delta_1,\delta_1\rangle,\qquad
  |D|=(D^*D)^{1/2}.
\]
When \(D\) is injective, \(m_\Gamma(D)=\int\log r\dd\mu_D(r)\).
In the possibly singular case put
\(m_\Gamma^+(D)=\int_{(0,\infty)}\log r\dd\mu_D(r)\).
For a finite group the latter is the log of the product of positive
singular values divided by the group order, with the empty product
equal to \(1\). Passing from a subgroup containing the support to
the ambient group preserves the law, by decomposition into right
cosets. For our real scalars, inversion of group elements conjugates
right multiplication to left multiplication by the adjoint. The two
absolute values have the same law by traciality.

Consider an abelian base \(B\) and an infinite cyclic shift \(t\).
Write elements as \(t^ib\) and Fourier transform in \(b\). A base
element \(b'\) acts at \(i\) by \(\chi(t^{-i}b't^i)\) and \(t\) shifts
\(i\) to \(i+1\). Thus \(Q-tP\), for \(P,Q\in\C B\), has columns
\begin{equation}\label{eq:bidiag}
                     Q_i e_i-P_i e_{i+1},
\end{equation}
with evaluations at the indicated translates of the Haar character
\(\chi\). The trace of a word in the operator and its adjoint is
the expected diagonal entry at \(0\), by character orthogonality.
The same expectation holds at every site by invariance of Haar measure.

Restrict the inputs to \(0,\ldots,N-1\) and use as outputs the same
interval, its translate by one, or the full range \(0,\ldots,N\).
The expected empirical singular law, counting the \(N\) eigenvalues
of the input Gram matrix by their square roots, converges weakly to
the infinite law in all three cases. Indeed each fixed Gram moment
agrees away from a bounded number of boundary sites, and polynomial
approximation applies on a common compact interval.

\subsection{An offset section}
For \(A\), restriction to \(\langle a,t\rangle\) gives \(Q_i=1\)
and \(P_i=w_i=2(1-Z_i)\) with independent Haar phases \(Z_i\).
Independence follows from the free basis \((a_{-i})_{i\in\Z}\)
of \(B\). Put
\[
 Y=\log|2(1-Z)|,\quad m=\E Y=\log 2,\quad
 \rho(u)=\E e^{-uY}\quad(0\le u<1),
\]
where \(Z\) has Haar law on the unit circle \(\T\). Jensen's formula
gives the mean. Deninger's formula \cite[Theorem~6]{Den} already
gives the infinite determinant, since the shift is ergodic and the
bounded weight is nonzero almost surely. We also need a tail bound.

\begin{lemma}\label{lem:moment}
If \(0<u<1\) and \(\rho(u)<1\), then
\[
             \int r^{-u}\dd\mu_A(r)\le\frac{\rho(u)}{1-\rho(u)}.
\]
Moreover \(A\) is injective and \(m_G(A)=\log 2\).
\end{lemma}

\begin{proof}
Use output sites \(1,\ldots,N\). The square matrix \(D_N\) has
diagonal \(-w_i\) and superdiagonal \(1\), so almost surely
\[
      |(D_N^{-1})_{jk}|=\prod_{i=j}^k |w_i|^{-1}
              \quad(j\le k),\qquad (D_N^{-1})_{jk}=0\quad(j>k).
\]
For any matrix \(C\), concavity of \(x^{u/2}\) applied to the
diagonal of \(C^*C\) in its spectral decomposition gives
\[
 \Tr |C|^u\le\sum_k\Big(\sum_j |C_{jk}|^2\Big)^{u/2}
                \le\sum_{j,k}|C_{jk}|^u .
\]
With \(C=D_N^{-1}\), independence bounds the expected normalized
trace by \(\sum_{h\ge1}\rho(u)^h\). These singular values are the
reciprocals of those of \(D_N\). Truncate \(r^{-u}\) from above,
pass to the weak limit and then remove the truncation. This proves
the bound. For \(x\in[-1/2,1/2]\) we have
\(|1-e^{2\pi i x}|\ge4|x|\), whence
\[
       \rho(1/4)\le 2\int_0^{1/2}(8x)^{-1/4}\dd x
                        =\frac4{3\sqrt2}<1 .
\]
The kernel projection therefore has trace zero and vanishes by
faithfulness. Markov's inequality gives the asserted power bound.
Since \(\sup_{0<r<\eps}r^u|\log r|\to0\), the same moment estimate
allows passage to the limit in the logarithm. Triangularity gives
\(N^{-1}\E\log|\det D_N|=\E Y\) for every \(N\).
\end{proof}

\subsection{The exponent}
We record the exact power on the infinite side. With the singular-value
convention the Novikov--Shubin invariant is the lower limit of
\(\log\mu_A((0,\eps])/\log\eps\), with value infinity for a gap.
For the historical positivity and rationality question see
L\"uck \cite[Conjecture~2.82]{LuckBook}. Irrational lamplighter
examples are due to Grabowski \cite[Theorem~7]{GrIrr}. Zero exponents
are known from Grabowski \cite[Theorem~2]{Gr} and the logarithmic
spectral laws of Kotowski and Vir\'ag
\cite[Theorems~3.10 and 4.2]{KV}.

The moment equation below has precedents in random hopping models.
The self-adjoint matrix with off-diagonal entries \(A,A^*\) has
absolute law \(\mu_A\) under normalized matrix trace. On the line
a diagonal unitary removes the phases, leaving alternating edge
weights \(1,|w_i|\). Dorsch and Schulz-Baldes
\cite[Theorem~1]{DSB} use a moment root for a power estimate.
De Moor, Sadel and Schulz-Baldes \cite[Theorem~1]{DMS} give an exact
off-critical exponent. Their bounded-log hypothesis
\cite[p.~10]{DMS} would exclude the present \(Y\), which is unbounded
below.

\begin{proposition}\label{prop:kappa}
There is a unique \(\kappa\in(0,1)\) with \(\rho(\kappa)=1\), and
\[
       \lim_{\eps\downarrow0}
       \frac{\log\mu_A((0,\eps])}{\log\eps}=\kappa .
\]
\end{proposition}

\begin{proof}
Strict convexity, \(\rho(0)=1\), \(\rho'(0)=-m<0\), and divergence at
\(1\) by the linear zero of the weight give existence and uniqueness.
Lemma~\ref{lem:moment} gives the lower bound on the exponent for
every \(0<u<\kappa\).

Under the probability measure tilted by \(e^{-\kappa Y}\), the mean
of \(Y\) is \(-b=-\rho'(\kappa)<0\). Both laws have finite variance
since \(\kappa<1\). Fix \(\eta>0\) and take consecutive strings of
\(\ceil{(1+2\eta)L/m}\) and \(\ceil{(1+2\eta)L/b}\) weights.
Write \(S_1,S_2\) for the two log sums. Under the original law on
the first string and the tilted law on the second, the event
\[
 S_1>(1+\eta)L,\qquad -(1+3\eta)L\le S_2\le-(1+\eta)L
\]
has probability tending to \(1\) by the law of large numbers. Returning
to the original law multiplies the density by \(e^{\kappa S_2}\).
Thus its original probability is at least
\(\tfrac12 e^{-\kappa(1+3\eta)L}\) for large \(L\).

Use one input site per weight. Start a vector at \(1\), propagate by
\(v_{i+1}=w_i v_i\) across all but the last edge and extend by zero.
The junction value has modulus \(e^{S_1}\). The two residual entries
have moduli \(1,e^{S_1+S_2}\), so the relative residual norm is
at most \(\sqrt2 e^{-(1+\eta)L}<e^{-L}\). Pack a long section with
these intervals separated by one unused site. Vectors from successful
intervals have disjoint supports, as do their images. Apply min--max
to their span, take expectations and let the section length tend to
infinity for fixed \(L\). Weak convergence on the closed interval
\([0,e^{-L}]\) gives
\[
        \mu_A([0,e^{-L}])
          \ge c_\eta L^{-1}e^{-\kappa(1+3\eta)L}.
\]
Letting \(L\to\infty\) and then \(\eta\downarrow0\) proves the
opposite bound.
\end{proof}

\section{Refining an arbitrary finite quotient}\label{sec:refine}

In any finite quotient \(F\), the regular matrix \(A_F\) is the
identity modulo \(2\). Thus its determinant is an odd integer.
This proves invertibility over \(\Q\), and gives \(m_F(A)\ge0\).

\begin{proposition}\label{prop:refine}
Fix a surjection \(\pi:G\to J\) to a finite group. For every
\(\lambda\in[0,\infty]\) there are finite quotients \(F\) of
arbitrarily large order through which \(\pi\) factors, with
\[
                   m_F(A)\longrightarrow e^{-\lambda}\log 2 .
\]
Here \(e^{-\infty}=0\). The approximating quotients for a fixed
\(\lambda\) need not themselves form a chain.
\end{proposition}

\subsection{Building the quotient}
Put \(m_0=\ord\pi(a)\), \(n_0=\ord\pi(t)\), and fix an odd prime
\(p\nmid m_0\). Choose positive integers \(M,N\) with
\[
       m_0\mid M,\qquad p\nmid M,\qquad n_0\mid N,\qquad M\ge2 .
\]
Let \(C_j\) denote a cyclic group of order \(j\). Set
\begin{equation}\label{eq:finite}
 \ell=pN,\qquad U=R/(M,X^\ell-1),\qquad
 F=U_{\rm add}\rtimes(C_\ell\times C_v),
\end{equation}
where \(v\) is any common multiple of \(\ord\pi(s)\) and the order
of multiplication by \(1+X\) on \(U\). The ring \(U\) is finite.
Indeed it is obtained by inverting \(1+X\) in the finite ring
\((\Z/M)[X]/(X^\ell-1)\), where already \(X^\ell=1\).
In a finite ring two positive powers of any element agree, so its
inverse after localization is a nonnegative power.

The actions by \(X,1+X\) give a surjection \(G\to F\). The additive
image of \(R\) in \(J\) is generated by conjugates of \(\pi(a)\),
so is killed by \(M\). Conjugation by \(\pi(t)^\ell\) is trivial.
It follows that the base map kills \(MR+(X^\ell-1)R\).
Consequently
\[
    (\bar b,i,j)\longmapsto \pi(b)\pi(t)^i\pi(s)^j
\]
is a well-defined surjective homomorphism \(F\to J\).
This argument allows arbitrary relations among the images of the
base and the two shifts in \(J\).

Write \(C(X)=1 + X^N + \cdots + X^{(p-1)N}\). We have
\begin{equation}\label{eq:crt}
 U\simeq U_0\times U_1,\qquad
 U_0=R/(M,X^N-1),\qquad U_1=(\Z/M)[X]/(C(X)).
\end{equation}
Indeed \(C(X)\equiv p\bmod (X^N-1)\), a unit modulo \(M\), giving
comaximality. In the second factor, \(C(0)=1\) and \(C(-1)\) equals
\(1\) or \(p\) according as \(N\) is odd or even. Thus both \(X\)
and \(1+X\) are units there. This proves \eqref{eq:crt} for composite
\(M\) as well, even when \(p\mid N\).

\subsection{Cyclic determinants and the probability of a zero weight}
The element is supported in \(U_{\rm add}\rtimes C_\ell\).
The full regular matrix repeats the subgroup matrix \(v\) times.
In the subgroup use the coordinates \(t^i b\), \(0\le i<\ell\),
and Fourier transform in \(b\in U\). There is one block of length
\(\ell\) for each character \(\chi\), even when its orbit is shorter.
As \(t^\ell=1\), expansion along the diagonal and the cyclic shift
gives
\begin{equation}\label{eq:block}
 D_\chi=1-\prod_{i=0}^{\ell-1}2(1-\chi(X^i)),\qquad
 m_F(A)=\frac{1}{\ell}\E_\chi\log|D_\chi|.
\end{equation}
The actual order of traversal is immaterial to the product. We call
a phase \(1\) a \emph{hit}. On a hit \(D_\chi=1\), so its log
contribution vanishes. All blocks are nonsingular.

Choose \(\chi\) uniformly and condition on its component on \(U_0\).
Write \(\chi(X^{j+kN})=\exp(2\pi i x_{jk}/M)\) for \(0\le j<N\)
and \(0\le k<p\). The \(U_0\)-component contributes the same
exponent \(c_j\) in each entry of row \(j\). Since \(C(X)\) is
monic of degree \((p-1)N\), the first \((p-1)N\) monomials give a
free basis of \(U_1\) over \(\Z/M\). The last \(N\) entries follow
from the relations \(X^j C(X)=0\). Thus, conditionally, the rows
are independent and each row is uniform subject to
\begin{equation}\label{eq:rows}
                     \sum_{k=0}^{p-1} x_{jk}=p c_j\pmod M.
\end{equation}
Any \(p-1\) entries in a row are independent uniform residues.
In particular all pairs are independent since \(p\ge3\).

Let \(\mathcal S\) denote the event of no hit. In each row the
probability of a hit lies between \(p/M-\binom p2/M^2\) and \(p/M\)
by the first two inclusion-exclusion bounds. More precisely the number
of rows without a hit for \(c_j=c\) is
\begin{equation}\label{eq:count}
      \frac{(M-1)^p+(-1)^p(M\mathbf 1_{\{c=0\}}-1)}{M}.
\end{equation}
Indeed insert the character sum for the constraint \eqref{eq:rows}.
Every nontrivial character sums to \(-1\) over nonzero residues,
and \(pc=0\) exactly when \(c=0\). For fixed \(p\) and large \(M\),
multiplication over rows now gives, uniformly in the first character,
\[
 \log\Pr(\mathcal S\mid\chi|_{U_0})
                =-\frac{\ell}{M}+O_p\left(\frac{\ell}{M^2}\right).
\]
Hence if \(M,N\to\infty\) and \(\ell/M\to\lambda\), then
\(\Pr(\mathcal S)\to e^{-\lambda}\), including both endpoints.

\begin{example}\label{ex:48}
For \(M=4,N=1,p=3\), the first factor vanishes since \(1+X=2\)
there before localization. Of the \(16\) rows with sum zero,
exactly \(6\) survive, the permutations of \((1,1,2)\) and
\((3,3,2)\). Writing \(\mathrm i^2=-1\), their determinants are
\(1\pm32\mathrm i\), each three times. The subgroup of order \(48\)
has determinant \(1025^3\). On the second factor \(1+X=-X^2\)
has order \(6\), so \(v=6\) gives an ambient quotient of order
\(288\) with determinant \(1025^{18}\). In particular there need
not be an integral inverse.
\end{example}

\subsection{Controlling the logarithm on surviving cycles}
For a uniform \(M\)-th root \(Z\) put \(Y_M=\log|2(1-Z)|\) when
\(Z\ne1\), and \(Y_M=0\) otherwise. The product of \(1-Z\) over
the nonidentity roots is \(M\), by differentiating \(X^M-1\) at
\(1\). Therefore
\[
  \E Y_M=(1-1/M)\log 2+\frac{\log M}{M}\longrightarrow m,\qquad
  |Y_M|\le C\log(2M).
\]
The bound follows from the spacing of the roots. Let \(S\) be the
sum of these variables over all entries. Condition only on the
\(U_0\)-character, before testing survival. The \(N\) independent row
sums have mean \(p\E Y_M\) and range at most \(2Cp\log(2M)\).
Consequently
\begin{equation}\label{eq:concentrate}
 \Pr\left(\left|S/\ell-\E Y_M\right|>\delta
               \,\middle|\,\chi|_{U_0}\right)
          \le 2\exp\left(-\frac{c\delta^2 N}{\log^2(2M)}\right).
\end{equation}
Indeed the second derivative of the log moment generating function
of a variable of range \(D\) is a tilted variance, at most \(D^2/4\).
After centering, the moment generating function is bounded by
\(\exp(u^2D^2/8)\) at \(u\). Multiplication and the exponential
Markov inequality, optimized over \(u\) for the two signs, give
\eqref{eq:concentrate}.

Choose \(M=m_0(1+pj)\) as \(j\to\infty\). Round \(N\) up to a
multiple of \(n_0\) from
\[
 \begin{cases}
    M^{3/4}, &\lambda=0,\\
    \lambda M/p,&0<\lambda<\infty,\\
    M^{3/2},&\lambda=\infty.
 \end{cases}
\]
These choices give \(\ell/M\to\lambda\). With
\(\delta=1/\log(2M)\), the exceptional probability in
\eqref{eq:concentrate} is \(o(1/M)\).
On \(\mathcal S\) outside the exceptional event, the product in
\eqref{eq:block} has modulus \(e^S\), with \(S/\ell=m+o(1)\)
uniformly. Thus \(\log|D_\chi|=S + O(e^{-m\ell/2})\) there.

A bound from below is still needed on the exceptional event.
Each \(D_\chi\) is a nonzero algebraic integer in
\(\Q(e^{2\pi i/M})\), and every conjugate has modulus at most
\(1+4^\ell\le5^\ell\). The absolute norm is a positive integer,
so
\begin{equation}\label{eq:norm}
    1\le |D_\chi|5^{\ell(\varphi(M)-1)},\qquad
    \frac{|\log|D_\chi||}{\ell}\le M\log 5 .
\end{equation}
Individual blocks can have negative log. For instance take
\(M=32,N=2,p=3\), trivial first character, and exponents
\((2,-2,2,-2,-4,4)\) in monomial order. Both row sums vanish.
Pairing conjugate phases gives
\[
 D_\chi=1-x^2y,\qquad
 x=4(2-\sqrt{2+\sqrt2}),\qquad y=4(2-\sqrt2).
\]
Squaring gives \(60/100<x<61/100\) and \(23/10<y<24/10\), whence
\(1/10<D_\chi<1/5\).

\begin{proof}[Proof of Proposition~\ref{prop:refine}]
By \eqref{eq:norm} the exceptional cycles contribute \(o(1)\) in
absolute mean after normalization. Cycles with a hit contribute zero.
On the remaining cycles the normalized log is uniformly \(m+o(1)\).
Their probability tends to \(e^{-\lambda}\), and \(|F|\ge\ell\to\infty\).
\end{proof}

\subsection{From density to cofinal chains}
\begin{proof}[Proof of Theorem~\ref{thm:A}, conclusion]
Enumerate the normal subgroups of finite index as
\((L_i)_{i\ge1}\).
This is possible since a finitely generated group has only finitely
many actions on a fixed finite set. Concatenate finite \(1/h\)-nets
in the compact set \(E\), for \(h=1,2,\ldots\), into a sequence
\((u_i)\) with cluster set \(E\). Start with \(K_0=K\).
At step \(i\) prescribe the diagonal image
\[
                 J=G/(K_{i-1}\cap L_i).
\]
Apply Proposition~\ref{prop:refine} with
\(\lambda=-\log(u_i/m)\) if \(u_i>0\) and \(\lambda=\infty\)
otherwise. Choose a refinement of order greater than \(|J|\) for
which \(|m_{G/K_i}(A)-u_i|<1/i\), where \(K_i\) is its kernel.
If desired one can also make all values distinct by first choosing
a small open subinterval within the tolerance, avoiding the finite
list of previous values, and approximating its midpoint.
The prime \(p\) and approximation threshold may change at every step.
The chain is strictly descending, is cofinal by construction, and
satisfies \eqref{eq:cluster}.

Conversely, along any residual chain the traces of all fixed words
eventually agree with their infinite traces. This gives weak
convergence of the singular laws on \([0,5]\). For fixed \(L>0\),
replacing \(\log r\) by \(\log\max(r,e^{-L})\) increases each finite
logarithm and permits passage to the limit. Letting \(L\to\infty\)
gives \(\limsup_i m_{G/K_i}(A)\le\log 2\). The lower bound is zero
by integrality. Boundedness gives a nonempty closed cluster set.
\end{proof}

\section{Periodic points and fourth homology}\label{sec:apps}

The same finite cokernel gives both applications. In each statement
one may prescribe a finite quotient before choosing the chain.

\begin{maincor}\label{cor:action}
The principal action of \(G\) on the compact abelian group
\[
                         X_A=\widehat{\Z G/\Z G A}
\]
is nonexpansive and has topological entropy \(\log 2\). The group
\(X_A\) is connected.
All the groups \(\Fix_L(X_A)\) for finite-index normal \(L\) are finite.
For every \(K,E\) as in Theorem~\ref{thm:A} there is a cofinal chain
refining \(K\) such that
\[
       \clust_{i\to\infty}
       \frac{\log|\Fix_{K_i}(X_A)|}{[G:K_i]}=E .
\]
In particular the normalized log counts can converge to zero.
\end{maincor}

\begin{proof}
The group is countable discrete amenable, and the square integral
operator \(A\) is injective. The entropy identity is therefore
Li and Thom's theorem \cite[Theorem~1.2]{LT}. The fixed group is
dual to the \(L\)-coinvariants of \(\Z G/\Z G A\). Right exactness
of coinvariants identifies these with the cokernel of
\[
       \Z[G/L]\longrightarrow\Z[G/L],\qquad f\longmapsto f A_{G/L},
\]
where on the right we use the image in the group ring. The order
is \(|\det A_{G/L}|\) by the integral index formula and the regular
conventions of Section~\ref{sec:infinite}. The claim follows from
\eqref{eq:cluster}.

For each prime \(q\), right multiplication by \(A\) in
\((\Z/q)[G]\) is injective. Grade by the homomorphism to \(\Z\)
sending \(t\) to \(1\) and \(s,R\) to \(0\). The lowest degree of
any nonzero multiplier survives in the product, since the two
other terms raise degree by one. Thus \(qf=hA\) over \(\Z G\)
implies \(q\mid h\) coefficientwise and then \(f\in\Z G A\).
The discrete module is torsion-free, so its dual is connected.
Proposition~\ref{prop:kappa} shows that \(A\) is not bounded below,
ruling out an inverse in \(\ell^1(G)\). Nonexpansiveness follows
from Deninger and Schmidt \cite[Theorem~1.1]{DS}.
\end{proof}

The \(\ell^1\)-unit assumption enters the periodic approximation
results of Deninger and Schmidt \cite[Theorems~5.7 and 6.1]{DS}
and Bowen's nonamenable result \cite[Theorem~1.3]{Bowen}.
Hayes \cite[Theorem~1.1(ii)]{Hayes} identifies sofic entropy with
the log determinant in the square injective case. That equality
does not identify the entropy with the growth of exact fixed groups
along a specified chain.

\begin{maincor}\label{cor:manifold}
There is a closed connected orientable PL manifold \(M^{12}\) with
\(\pi_1 M=G\) such that, after prescribing any finite normal cover,
every nonempty closed \(E\subseteq[0,\log 2]\) occurs as
\[
       \clust_{i\to\infty}
       \frac{\log|\Tor H_4(M_i;\Z)|}{[M_i:M]}=E
\]
for a cofinal tower of connected finite normal covers refining that
cover. Here \([M_i:M]\) denotes the number of sheets.
In fact \(H_4(M_i;\Z)\) is finite at every level.
\end{maincor}

\begin{proof}
Let \(W\) be the presentation complex of \eqref{eq:pres}. In
\(W\vee S^4\), let \(\sigma\) be the based sphere class. Attach a
single \(5\)-cell along
\[
             \sigma-2t\sigma+2ta\sigma\in\pi_4(W\vee S^4),
\]
using the fundamental group action. Concretely, pinch the attaching
sphere into three spheres, transport their base points along the
indicated loops and use degrees \(1,-2,2\). In the resulting complex
\(Y\), a lift of this cell has cellular boundary with precisely these
coefficients on the lifted spheres. There are no \(3\)-cells.
Thus for \(F=G/L\) the cover \(Y_L\) has in degrees \(5,4,3\) the
complex
\[
                \Z F\xrightarrow{\,\cdot A_F\,}\Z F\longrightarrow 0.
\]
It follows that \(H_4(Y_L;\Z)\) is finite of order \(|\det A_F|\).

Take a finite simplicial model of \(Y\) of dimension at most \(5\).
One obtains it inductively by simplicial approximation of each
attaching map and use of its mapping cylinder and cone. Embed the
model linearly in \(\R^{13}\) by general position, and take a compact
PL regular neighborhood \(V\). It retracts onto the model. Thickening
simplices in increasing dimension gives handles of index at most
\(5\), one thickened \(j\)-simplex having core dimension \(j\).
See Rourke and Sanderson \cite[Chapters~3, 5 and 6]{RS} for regular
neighborhoods, general position and PL handles.

Put \(M=\partial V\). The dual handle decomposition of \((V,M)\)
has indices at least \(13-5=8\). Thus \(M\) is connected and
\(M\hookrightarrow V\) induces an isomorphism on fundamental groups.
These relative handles lift to every finite cover, so the relative
homology in degrees \(4,5\) vanishes there. We obtain
\[
            H_4(M_L;\Z)\simeq H_4(V_L;\Z)\simeq H_4(Y_L;\Z).
\]
The boundary is closed and inherits an orientation from \(V\).
Theorem~\ref{thm:A} now proves the result with the same chain as
in Corollary~\ref{cor:action}.
\end{proof}

Kammeyer \cite[Theorem~6]{Kam} gives a free cocompact CW example for
\(L^2\)-torsion approximation. Ferudun \cite[Theorem~2]{Fer} realizes
an alternating homological torsion limit on a finite three-dimensional
complex. Corollary~\ref{cor:manifold} concerns a single degree on a
fixed closed PL manifold. We make no claim that its universal cover
is contractible and do not compute alternating torsion. The construction
does not refute Bergeron and Venkatesh's Conjecture~1.3
\cite[\S1.2]{BV}, which concerns congruence towers of cocompact
arithmetic lattices with arithmetic coefficient modules.

\section{The defect in finite Heisenberg quotients}\label{sec:defect}

Let
\[
 H=\langle t,y,z\mid tyt^{-1}=yz,\ z\text{ central}\rangle,\qquad
 D=Q(y)-tP(y),
\]
where \(P,Q\in\Z[Y^{\pm1}]\) are nonzero. For a Laurent polynomial
\(P\) let \(m(P)=\int_\T\log|P(u)|\dd u\), with normalized Haar
measure. Suppose
\[
                    a=m(P)>b=m(Q).
\]
Multiplication on the left by \(-t^{-1}\) and reversal of the
shift handle the opposite strict inequality, with the roles of the
polynomials interchanged.

In a finite quotient \(F\) keep the same letters for the generators.
Define
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 B_F&=\langle y,z\rangle,& n&=\ord(z),&
 r&=\ord(y\bmod\langle z\rangle),\\
 y^r&=z^s,& k&=[F:B_F],& t^k&\in B_F.
 \end{aligned}
\end{equation}
Here \(s\) is taken modulo \(n\). Commuting \(y^r\) with \(t\)
and \(t^k\) with \(y\) gives \(n\mid r\) and \(n\mid k\).
For a uniform character of \(B_F\) write \(\eta=\chi(y)\),
\(\zeta=\chi(z)\). The \(nr=|B_F|\) possibilities are precisely
\[
              \zeta^n=1,\qquad \eta^r=\zeta^s .
\]
Put \(d=\ord(\zeta)\) and \(w=\eta^d\). A \emph{\(P\)-hit} means
that \(P\) vanishes somewhere on the orbit
\(\{\eta\zeta^i:0\le i<d\}=\{u:u^d=w\}\). Denote the probability
by \(h_P\), and the probability of both a \(P\)-hit and a \(Q\)-hit
on the same orbit by \(h_{PQ}\). The two zeros may be distinct.
Write \(\tau\) for the divisor count and \(\varphi\) for Euler's
totient.

\begin{mainthm}\label{thm:D}
The operator \(D\) on \(\ell^2(H)\) is injective with
\(m_H(D)=a\). For every finite quotient \(F\) of \(H\),
\begin{equation}\label{eq:defect}
   m_F^+(D)=a-(a-b)h_P+
    O_{P,Q}\left(\frac{\tau(n)\log(2n)}{n}+h_{PQ}\right).
\end{equation}
The constant is independent of the orders \(r,k\), the relation
\(y^r=z^s\) and the element \(t^k\in B_F\). If \(P\) has \(v_P\)
distinct roots of unity as zeros, then
\begin{equation}\label{eq:hits}
              h_P\le \frac{v_P}{nr}\sum_{d\mid n}d\varphi(d).
\end{equation}
In particular \(m_F^+(D)\to m_H(D)\) in the net of all finite
quotients ordered by refinement.
\end{mainthm}

The simultaneous-hit error can have order one along residual chains.
It vanishes if either polynomial has no root of unity as a zero.
The strict inequality of measures and integrality will both be used
in the logarithmic estimates.

\subsection{The infinite value by rectangular sections}
Deninger \cite[Theorem~11(a)]{Den} gives the Heisenberg formula for
a constant layer, and Lind and Schmidt \cite[\S8]{LS} discuss
linear layers, including the expansive case in their Theorem~8.9.
We give a direct argument allowing zeros of \(Q\), so that no
boundedness of \(P/Q\) is required.

Fourier transform on \(\langle y,z\rangle\simeq\Z^2\) gives
\eqref{eq:bidiag} with \(P_i=P(\eta\zeta^{-i})\) and
\(Q_i=Q(\eta\zeta^{-i})\) for independent Haar \(\eta,\zeta\).
Take \(N\) inputs and all \(N+1\) output sites. Let \(B_N\) be
the input Gram matrix, hence the principal compression of the
infinite fiber Gram operator \(B\). By Cauchy--Binet, deleting in
turn each of the \(N+1\) output rows,
\begin{equation}\label{eq:gram}
       \det B_N=\sum_{j=0}^N
        \left|\prod_{i<j}Q_i\prod_{j\le i<N}P_i\right|^2 ,
\end{equation}
where indices start at \(0\). Each minor has just the displayed
matching. All factors are nonzero almost surely.

Let \(S_j=\sum_{i<j}(\log|Q_i|-\log|P_i|)\).
The increments have mean \(b-a<0\) and finite second moment since
a polynomial has only logarithmic singularities in its log modulus.
They are pairwise independent. Indeed for \(i\ne j\) the map
\((\eta,\zeta)\mapsto(\eta\zeta^{-i},\eta\zeta^{-j})\) is a surjective
torus endomorphism and preserves Haar measure. Thus
\[
                  \E\max_{0\le j\le N} S_j=o(N).
\]
To see this, center the increments and pad to the next power of two
\(L\) with zeros. Each prefix is a sum over at most one dyadic
interval of each length. For a fixed length the maximum absolute
interval sum over the dyadic partition has expectation at most the
square root of the sum of the expected squares, hence \(O(\sqrt N)\)
by orthogonality. Summing over the \(1+\log_2 L\) lengths suffices
because the drift is negative and \(S_0=0\). Factoring out
\(\prod_i |P_i|^2\) in \eqref{eq:gram} now gives
\begin{equation}\label{eq:rect}
  a\le \frac{\E\log\det B_N}{2N}
     \le a+\frac{\E\max_j S_j}{N}+\frac{\log(N+1)}{2N}
     \longrightarrow a .
\end{equation}

For precision, let \(I=\int\log r\dd\mu_D(r)\), initially allowing
\(-\infty\) and including zero. Weak convergence with the logarithm
clipped from below gives \(a\le I\) by \eqref{eq:rect}. In particular
\(D\) is injective. For the other inequality, if \(\Pi_N\) is the
input projection and \(h>0\), then on its range
\[
        \log(B_N+h)\ \ge\
              \Pi_N\log(B+h)\Pi_N .
\]
Indeed compression of \((B+h+v)^{-1}\) dominates
\((B_N+h+v)^{-1}\) by the Schur complement. Integrate the resolvent
formula for \(\log\) over \(v\ge0\). Taking normalized traces and
expectations, the right side has mean
\(\int\log(r^2+h)\dd\mu_D(r)\) by stationarity. Let \(h\downarrow0\)
by monotone convergence from above. This gives
\(2I\le N^{-1}\E\log\det B_N\), hence \(I=a\).
This use of positive compression is related to the amenable
compression formula of Li and Thom \cite[Theorem~1.4]{LT}.

\subsection{The finite blocks}
Write the group elements as \(t^i b'\) with \(b'\in B_F\) and
\(0\le i<k\). Fourier transform on the right in \(b'\) gives one
block per character, with a factor \(\xi=\chi(t^k)\) when the
shift returns from \(k-1\) to \(0\). No cyclic complement is
required. Put
\[
      P_d(w)=\prod_{u^d=w}P(u),\qquad Q_d(w)=\prod_{u^d=w}Q(u).
\]
Expansion by the two cyclic matchings, or direct subtraction for
\(k=1\), gives the determinant
\begin{equation}\label{eq:seam}
                \Delta_\chi=Q_d(w)^{k/d}-\xi P_d(w)^{k/d}.
\end{equation}
The normalized logarithm is the average over characters of the
block logarithm divided by \(k\), using positive singular values on
singular blocks. Given \(\zeta\), \(w\) is uniform on the grid
\begin{equation}\label{eq:grid}
            w^M=\zeta^s,\qquad M=r/d ,
\end{equation}
since each point has \(d\) preimages. Every such \(w\) has order
dividing \(dM\). Each torsion zero of \(P\) gives at most one
grid point with a \(P\)-hit. The conditional probability is at most
\(v_P/M\). Averaging with weights \(\varphi(d)/n\) proves
\eqref{eq:hits}.

In modulus estimates on the circle one may remove a Laurent
monomial from each polynomial. For the resulting
\(P(Y)=c\prod_j(Y-\alpha_j)\) we have, up to sign,
\[
        P_d(w)=c^d\prod_j(w-\alpha_j^d),\qquad
        m(P_d)=ad,\qquad \max_{|w|=1}|P_d(w)|\le C_P e^{ad}.
\]
The first equality follows by taking the resultant with \(Y^d-w\).
In particular \(P_d\) has integral coefficients and bounded degree
in \(w\). The estimates follow from Jensen's formula and
\(|w-\alpha_j^d|\le2\max(1,|\alpha_j|)^d\). The analogous statements
hold for \(Q\). Removing monomials changes only unit phases in
\eqref{eq:seam}.

\subsection{Two bounds for small determinants}
We first record the form of the linear forms estimate we need.
Write \(h(\beta)\) for the absolute logarithmic Weil height, the
logarithmic Mahler measure of the primitive minimal polynomial divided
by its degree.

\begin{lemma}\label{lem:separation}
For nonzero algebraic \(\beta\) of degree at most \(D_0\), integers
\(j,l\ge1\), and \(\omega^l=1\) with \(\beta^j\ne\omega\), one has
\[
 \log\frac{|\beta^j-\omega|}{\max(1,|\beta|)^j}
          \ge -C_{D_0}(1+h(\beta))\log(2jl).
\]
\end{lemma}

\begin{proof}
Inverting \(\beta,\omega\) together if necessary reduces to
\(|\beta|\le1\), preserving the height and the normalized distance.
If \(\beta^{jl}=1\), use the spacing of distinct \(l\)-th roots
of unity. Otherwise
\[
               0<|\beta^{jl}-1|\le l|\beta^j-\omega|.
\]
It suffices to consider the case when the left side is below \(1/2\).
Then the principal logarithm of \(\beta^{jl}\) is nonzero and equals
\(\Lambda=jl\log\beta-2v\log(-1)\) for \(|v|\le jl+1\), with
\(|\Lambda|\le2|\beta^{jl}-1|\). Matveev's estimate
\cite{Mat}, in the form of \cite[Theorem~1]{Ev}, gives
\(\log|\Lambda|\ge-C_{D_0}(1+h(\beta))\log(2jl)\).
Indeed the field is \(\Q(\beta)\), the logarithm of \(-1\) has
bounded size, and \(|\log\beta|\le D_0 h(\beta)+\pi\) by the
height bounds for \(\beta,\beta^{-1}\). Omit the second term if
\(v=0\). Absorbing \(\log(2l)\) proves the assertion. In particular
the degree of the field of \(\omega\) never enters the constant.
\end{proof}

The second bound applies even to singular blocks. Let \(\mathcal B\)
be a set of characters stable under the Galois group of a cyclotomic
field containing their values. The projection onto the corresponding
blocks is rational, since it is a sum of character projections for
right translations by \(B_F\). It commutes with left convolution and
its adjoint. Its image meets the standard integer lattice in a full
lattice stable under the integral Gram matrix \(D_F^*D_F\).
On this image the product of the nonzero eigenvalues is a positive
integer, by the first nonzero coefficient of the characteristic
polynomial. Taking half the log and using the operator norm bound
gives
\begin{equation}\label{eq:lattice}
 0\le \text{contribution of \(\mathcal B\) to \(m_F^+(D)\)}
    \le \frac{|\mathcal B|}{nr}\log(\norm{P}_1+\norm{Q}_1).
\end{equation}
Here the norms are coefficient sums in absolute value. Compare the
integral lattice argument of Ferudun \cite[Lemma~4]{Fer}. This
lower bound applies to the whole invariant collection.

Fix a sufficiently large cutoff \(d_0\) depending only on \(P,Q\).
The characters with \(d\le d_0\) have mass \(O_{d_0}(1/n)\).
Discard them, then discard the simultaneous hits at the remaining
orders. Both sets are Galois stable by integrality. By
\eqref{eq:lattice}, their total cost, including the proposed bounded
main term \(a-(a-b)\mathbf 1_{\{P\text{-hit}\}}\), is
\(O_{P,Q}(1/n+h_{PQ})\). All estimates below concern \(d>d_0\).

\subsection{Small grids}
Suppose \(M\le d^2\). Away from \(P\)-hits we have
\begin{equation}\label{eq:small}
                \log|P_d(w)|=ad+O_P(\log(2d)).
\end{equation}
For each unit-circle root \(\alpha_j\) apply
Lemma~\ref{lem:separation} to \(\alpha_j^d\) versus \(w\), with
\(j\) in that lemma equal to \(d\) and \(l=dM\). For the fixed roots
off the circle, the normalized distances are bounded above and
below for large \(d\). This proves \eqref{eq:small}, and the same
argument works for \(Q_d\) off its zeros. If \(P_d(w)\ne0\), the
ratio \(|Q_d(w)|/|P_d(w)|\) is at most
\(\exp(-(a-b)d+O_{P,Q}(\log(2d)))<1/2\).
Thus in \eqref{eq:seam} the \(P_d\)-term dominates uniformly for
all \(k/d\ge1\) and all phases. A sole \(P\)-hit leaves just the
\(Q_d\)-term. On every retained block,
\begin{equation}\label{eq:smallanswer}
 \frac{\log|\Delta_\chi|}{k}
       =a-(a-b)\mathbf 1_{\{P\text{-hit}\}}
                   +O_{P,Q}\left(\frac{\log(2d)}d\right).
\end{equation}

\subsection{Large grids and logarithms off the exceptional orbits}
When \(M>d^2\), the factor \(\log(2d^2M)\) from a pointwise
estimate can be arbitrarily large. We estimate the log on the grid
as a whole. After clearing monomials as above put
\[
 H_d(w)=w^{D_*}\big(P_d(w)P_d(w^{-1})-Q_d(w)Q_d(w^{-1})\big)
\]
with a fixed exponent \(D_*\) large enough to clear negative powers.
This is an integer polynomial of bounded degree. On the circle
\[
 |H_d(w)|=\big||P_d(w)|^2-|Q_d(w)|^2\big|.
\]
Its coefficients are \(\exp(O_{P,Q}(d))\) in size by the circle
upper bounds. Evaluating at a maximum of \(|P_d|\), which is at
least \(e^{ad}\), gives \(\norm{H_d}_\infty\ge e^{2ad}/2\)
for large \(d\). The elementary bound
\(\norm{H_d}_\infty\le2^{\deg H_d}\exp(m(H_d))\) yields
\begin{equation}\label{eq:Hheight}
                2ad-O_{P,Q}(1)\le m(H_d)\le 2ad+O_{P,Q}(1).
\end{equation}
Every root of \(H_d\) has bounded degree and height \(O_{P,Q}(d)\),
by Gauss's lemma and the nonnegative measure of each nonzero
integral factor. Every torsion root has bounded order since its
cyclotomic degree is bounded. For points of such orders the proof of
\eqref{eq:small} applies with that order as \(l\), regardless of
\(M\). Thus equality of the two nonzero moduli is impossible for
large \(d\). The grid zeros of \(H_d\) are exactly the simultaneous
hits.

Let \(U\) be the grid \eqref{eq:grid} with these zeros removed.
With the \emph{full} grid size in the denominator, we claim
\begin{equation}\label{eq:gridlog}
  \frac1M\sum_{w\in U}\log|H_d(w)|
    \ge m(H_d)-O_{P,Q}\left(\frac{d\log(2Md)}{M}\right).
\end{equation}
Factor \(H_d\) over \(\C\) and write each log distance as
\(\log\max(1,|\beta|)\) plus the log of the normalized distance
to the root \(\beta\). For a nonzero root off the grid the full
product of normalized distances is
\[
          \frac{|\beta^M-\zeta^s|}{\max(1,|\beta|)^M}.
\]
Its logarithm is at least \(-O_{P,Q}(d\log(2Md))\) by
Lemma~\ref{lem:separation}, with \(j=M,l=d\).
A zero root contributes normalized product \(1\).
For a root on the grid, excluding its own point gives product \(M\)
by differentiation of \(w^M-\zeta^s\). Each further deletion reduces
the sum of log distances by at most \(\log 2\), since the normalized
distances are at most \(2\). There are boundedly many deletions
and factors, including multiplicity. The deleted copies of \(m(H_d)\)
cost \(O_{P,Q}(d)\) in total by \eqref{eq:Hheight}. This proves
\eqref{eq:gridlog}.

Write \(V_w=\max(|P_d(w)|,|Q_d(w)|)\). On \(U\), for every
character over \(w\), the reverse triangle inequality gives
\[
   \left(\frac{|H_d(w)|}{2V_w}\right)^{k/d}
     \le \big||P_d(w)|-|Q_d(w)|\big|^{k/d}
     \le |\Delta_\chi|\le 2 V_w^{k/d}.
\]
The middle bound uses \((x+y)^j-y^j\ge x^j\) for \(x,y\ge0\)
and integral \(j\ge1\). These bounds are uniform in the individual
phases \(\xi\), which can vary above a single grid point.
For the conditional mean over the retained characters, still divided
by the total number at this \(\zeta\), the normalized log is at least
\[
 \frac1d\left(m(H_d)-O_{P,Q}\left(\frac{d\log(2Md)}{M}\right)
                                 -ad-O_{P,Q}(1)\right),
\]
using \(\log V_w\le ad+O_{P,Q}(1)\). Its upper bound is
\(a+O_{P,Q}(1/d)\). By \eqref{eq:Hheight} this mean is therefore
\(a+O_{P,Q}(1/d+\log(2Md)/M)\). The entire \(P\)-hit probability
is \(O_P(1/M)\) conditionally, so the same estimate holds for the
difference from the retained main term in \eqref{eq:smallanswer}.
For \(M>d^2\) this error is \(O_{P,Q}(\log(2d)/d)\).

Averaging the two grid estimates over \(\zeta\) costs at most a
constant times
\[
       \frac1n\sum_{d\mid n}\varphi(d)\frac{\log(2d)}d
                       \le\frac{\tau(n)\log(2n)}n .
\]
Restoring the discarded characters by \eqref{eq:lattice} proves
\eqref{eq:defect}.

\begin{corollary}[Logarithms on the complementary orbits]\label{cor:log}
Let \(L_\chi\) be \(1/k\) times the log product of positive singular
values in the block for \(\chi\). Let \(\mathcal U\) be the event
that \(P_d(w)\ne0\). Then
\[
 \E_\chi\big[\mathbf 1_{\mathcal U}|L_\chi-a|\big]
                \ll_{P,Q}\frac{\tau(n)\log(2n)}n .
\]
In particular these orbits contribute
\(a(1-h_P)+O_{P,Q}(\tau(n)\log(2n)/n)\) to \(m_F^+(D)\).
\end{corollary}

\begin{proof}
On retained blocks put
\(e_\chi=L_\chi-a+(a-b)\mathbf 1_{\{P_d(w)=0\}}\).
The preceding grid estimates bound the absolute value of the
conditional mean of this error, with discarded entries counted as
zero, by \(O_{P,Q}(\log(2d)/d)\). Its positive part is bounded
pointwise by \(O_{P,Q}(1/d)\) by \eqref{eq:seam} and the circle
upper bounds, using just \(Q_d\) on a sole \(P\)-hit.
Now \(|e_\chi|=2(e_\chi)_+-e_\chi\), giving the same mean bound
for the absolute error. Restrict to \(\mathcal U\) and average
over the large orders as before. At small orders the intersection
with \(\mathcal U\) is Galois stable. The individual \(L_\chi\)
are bounded above by the log norm bound, and their sum on this
intersection is nonnegative by \eqref{eq:lattice}. Their absolute
sum is therefore at most twice the upper bound times the number
of terms, costing \(O_{P,Q}(1/n)\) in the full mean.
\end{proof}

\section{Cofinal convergence and residual Heisenberg chains}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:D}]
Define
\begin{equation}\label{eq:L}
 L(n)=\frac{1}{n^2}\sum_{d\mid n}d\varphi(d)
      =\prod_{p^j\parallel n}\frac{p+p^{-2j}}{p+1}.
\end{equation}
The product follows by multiplicativity and summing the prime-power
geometric series. In the directed net of all finite quotients, \(n\)
is eventually divisible by every given positive integer \(q\), since
the image of \(z\) has order \(q\) in the reduction modulo \(q\).
Each factor in \eqref{eq:L} decreases with \(j\) and is at most
\(1-1/p+1/p^2\). By divergence of the sum of reciprocals of the
primes the product tends to zero. Since \(n\mid r\),
\[
             h_{PQ}\le h_P\le v_P(n/r)L(n)\longrightarrow0 .
\]
Also \(n\to\infty\) and \(\tau(n)\le2\sqrt n\).
Equation~\eqref{eq:defect} gives the claimed convergence.
\end{proof}

\subsection{The three-term example}
Take \(P=c(1-Y)\), \(Q=1\) with integer \(c\ge2\), and write
\(D_c=1-ct(1-y)\). This includes Kammeyer's element for \(c=2\)
under \(t=x_0,\ y=x_0^{-1}x_1\). Reduction modulo a prime dividing
\(c\) proves nonsingularity in every finite quotient. Put
\[
                  g=\gcd(n,s),\qquad h=\ord_F(y)=rn/g.
\]
The latter identity follows since \(y^r=z^s\) has order \(n/g\)
and \(r\) is the order modulo \(\langle z\rangle\).
A hit means \(w=1\). The grid contains \(1\) precisely when
\(d\mid s\), in which case the conditional hit probability is \(d/r\).
Thus
\[
    h_P=\frac1{nr}\sum_{d\mid g}d\varphi(d)
        =\frac{L(g)}{h/g}.
\]
The logarithm on every hit block is zero, and
Corollary~\ref{cor:log} gives the formula
\begin{equation}\label{eq:twist}
 m_F(D_c)=\log c\left(1-\frac{L(g)}{h/g}\right)
       +O_c\left(\frac{\tau(n)\log(2n)}n\right).
\end{equation}
For example, when \(n=r=3\), the choices \(s=0,1\) yield hit
fractions \(7/9,1/9\), respectively. The central order alone does
not determine the loss.

On a descending residual chain, \(n\to\infty\) since \(z\) has
infinite order. For a refinement, decorate the new parameters with
primes. The induced surjections on the central subgroups and on the
base modulo these subgroups give \(n\mid n'\) and \(r\mid r'\).
Taking the image of \(y^{r'}=z^{s'}\) shows that
\(s'\equiv(r'/r)s\bmod n\). Hence \(g\mid g'\), so \(L(g)\)
decreases weakly to some \(B\). Since \(g\mid n\mid r\), \(h/g\)
is a positive integer. By \eqref{eq:twist} the cluster set of
\(m_F(D_c)/\log c\) consists exactly of
\[
        1-B/j\quad\text{for each integer \(j\) recurring
                         infinitely often as \(h/g\),}
\]
together with \(1\) if \(h/g\) is unbounded. Indeed every sequence
of positive integers has a constant subsequence or a subsequence
tending to infinity. In particular the cluster set is at most
countable on any residual chain and is \(\{1\}\) on cofinal chains.

\subsection{Principal levels and prior work}
At odd principal levels \(q=p^i\) we have \(n=r=k=q,\ s=0\).
The change of generators above preserves these parameters, since
in the class-two power formula the central correction has exponent
divisible by \(q\) when \(q\) is odd. Equation~\eqref{eq:L} gives
\(L(q)\to p/(p+1)\), hence
\begin{equation}\label{eq:principal}
             \exp m_{H_3(\Z/q)}(D_c)\longrightarrow c^{1/(p+1)} .
\end{equation}
Boschheidgen's 2022 preprint \cite[Theorems~1.2 and 4.2]{Bos}
computes the limiting algebraic zero-eigenvalue proportion
\(p/(p+1)\) for \(x_0-x_1\). In each block this weighted shift is
nilpotent on a hit and invertible otherwise. This explains the hit
mass. The singular zero mass of \(1-2(x_0-x_1)\) itself is always
zero, and the logarithm on the complementary orbits requires a
separate estimate.

Ferudun \cite[Theorem~1]{Fer} gives the exact limit \(2^{1/(p+1)}\)
in an unrefereed manuscript. Guo et al.\ \cite[Appendix~J.5]{Epoch}
report the general multiplier formula \eqref{eq:principal} with
finite representation calculations and an analytic outline. Their
discussion distinguishes the mechanized finite calculation from the
estimates required for the limit. Immediately before Appendix~J.5.1
they also mention follow-up work on classifying chains, constructing
nonconvergent examples and recovering convergence under cofinality.
We claim no priority for these phenomena. The estimate proved here
specifies the dependence on the relations in \emph{arbitrary} finite
quotients for two integral Laurent layers of unequal measure, including
the error from simultaneous hits.

For a concrete residual chain with two limits, let \(n_i=k_i=p^i\)
and alternate \(r_i=n_i\) and \(r_i=pn_i\), with \(s_i=0\).
Take \((C_{r_i}\times C_{n_i})\rtimes C_{n_i}\) with the indicated
shear \(y\mapsto yz\), \(z\mapsto z\). It is well defined since
\(n_i\mid r_i\), and the shear raised to \(n_i\) is trivial.
The coordinate orders divide the next ones and tend to infinity.
Reduction maps therefore give nested kernels with trivial intersection
by the normal form \(y^u z^v t^w\). The limits in units of \(\log c\)
are \(1/(p+1)\) and \(p/(p+1)\). No quotient in this tower refines
a nontrivial congruence quotient at another prime.

\begin{remark}
The resemblance between \(D_2\) and \(A\) can be made algebraic.
The wreath subgroup of \(G\) maps onto \(H\) by \(a_j\mapsto yz^j\)
and \(t\mapsto t\), sending \(A\) to \(D_2\). Every pullback of
a Heisenberg kernel contains \(a_0a_1^{-2}a_2\ne1\).
Moreover the image of the base under an extension to \(G\) would
have to commute with \(y\), hence lie in \(\langle y,z\rangle\)
by the Heisenberg normal form. It would equal that subgroup. There
the sum of the identity and the shear has determinant \(4\), whereas
conjugation by \(s\) must act by this sum and be invertible.
Thus this quotient of the wreath subgroup cannot yield the
refinements in Theorem~\ref{thm:A}.
\end{remark}

\subsection*{Exact finite checks}
The accompanying \texttt{verify\_certificates.py} checks, among other
identities, the offset inverses, \eqref{eq:gram}, the counts in
\eqref{eq:count}, and the determinants in Example~\ref{ex:48}.
It compares cyclotomic products with signed return counts via Newton's
identities, tests the negative block logarithm in Section~\ref{sec:refine},
and includes nontrivial relations \(y^r=z^s\) and \(t^k\in B_F\).
For the singular reduction of \((1-2t)(1-y)\) modulo the level \(2\)
Heisenberg subgroup, the product of the positive squared singular
values is \(57600\). These finite checks illustrate the formulas.
The limiting statements and the choice of chains are proved above.

\subsection*{Use of generative AI}
The author used generative AI tools for mathematical exploration,
checking of proofs, editing of the manuscript, and preparation of the
companion verification code. The author takes responsibility for
the content of this paper.

\end{document}